\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage[affil-it]{authblk}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Pivotal structures and weak integrality from finite braid images},
  pdfauthor={Zhenyu Sun},
  pdfkeywords={braided fusion categories, property F, sphericalization, weak integrality}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\R}{\mathcal R}
\newcommand{\E}{\mathcal E}
\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\coev}{\mathrm{coev}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Vect}{\mathrm{Vec}}
\newcommand{\sVec}{\mathrm{sVec}}
\newcommand{\rk}{\operatorname{rk}_{f}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\sph}{\mathrm{sph}}
\newcommand{\ad}{\mathrm{ad}}

\title{Pivotal structures and weak integrality\\from finite braid images}
\author{Zhenyu Sun}
\date{December 13, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every complex braided fusion category with property~F is weakly integral and admits a unique positive spherical structure. No pivotal structure is assumed. After reducing the M\"uger center, we show that the positive lifts of simple objects in the sphericalization span a tensor subcategory. The key estimate approximates the projection onto transparent summands by a finite group average of braids. Its error decays exponentially in normalized Frobenius--Perron rank. Compression to a coevaluation line then forces a strictly positive normalized trace. In the slightly degenerate case, symmetric powers show that the negative contribution of the odd line cannot cancel the contribution of the unit. If weak integrality fails, we exhibit a braid representation with infinite image. Its number of strands is an explicit function of the Frobenius--Perron dimension of the category.
\end{abstract}

\tableofcontents

\section{Introduction}

Let $\C$ be a braided fusion category over $\CC$. For each object $X$ and each $n\ge2$, the braiding defines a representation
\begin{equation*}
  \rho_n^X\colon B_n\longrightarrow\Aut_{\C}(X^{\otimes n})
\end{equation*}
of the braid group on $n$ strands. We say that $\C$ has \emph{property~F} if all these linear images are finite, including those for finite direct sums.

Write $\Irr(\C)$ for a set of representatives of the simple isomorphism classes and $f(X)=\FPdim(X)$. The two dimensions of $\C$ that we compare are
\begin{equation*}
  D=\FPdim(\C)=\sum_{X\in\Irr(\C)} f(X)^2\,,\qquad
  \dim(\C)=\sum_{X\in\Irr(\C)} |X|^2\,,
\end{equation*}
where $|X|^2$ is the intrinsic squared norm of $X$, defined without a pivotal structure. The category is \emph{weakly integral} if $D\in\ZZ$ and \emph{pseudo-unitary} if $\dim(\C)=D$. Naidu and Rowell~\cite[Conjecture~2.3]{NR} conjectured that property~F is equivalent to weak integrality. We prove the forward implication.

\begin{theorem}\label{thm:main}
Let $\C$ be a braided fusion category over $\CC$ with property~F. Then
\begin{equation*}
  \dim(\C)=\FPdim(\C)\in\ZZ\,.
\end{equation*}
In particular, $\C$ admits a unique positive spherical structure, that is, a monoidal natural isomorphism $j\colon\id_{\C}\to(-)^{**}$ for which the left and right dimensions of every simple object $X$ both equal $f(X)$.
\end{theorem}

This proves the pivotal structure conjecture of Etingof, Nikshych and Ostrik~\cite[Conjecture~2.8]{ENO} for braided fusion categories with property~F. We also obtain $f(X)^2\in\ZZ$ for every simple $X$. Corollary~\ref{cor:bound} derives the same conclusions from finiteness of a single braid image on a tensor power of $\bigoplus_{X\in\Irr(\C)}X$. The exponent depends only on $D$.

For pivotal braided fusion categories, Li and Ruan~\cite[Theorem~1.1]{LR} prove that property~F implies weak integrality if left dimensions are positive on nonzero objects of $\C'\cap\C_{\ad}$. Here $\C'$ is the M\"uger center and $\C_{\ad}$ is the adjoint subcategory generated by $XX^*$ for simple $X$. Asher, Berean-Dutcher, C\'ordova, Parra-Martinez and Tuddenham~\cite[Theorems~1.1 and~5.3]{AB} deduce pseudo-unitarity and weak integrality from property~F in the nondegenerate pivotal case and, under the same positivity condition, in the degenerate pivotal case.

\paragraph{Proof strategy.}
We reduce the M\"uger center to $\Vect$ or $\sVec$ and pass to the sphericalization. Each simple has two lifts of opposite dimensions. To descend the spherical structure along the positive lifts, we must show that every simple summand $Z$ of a product $XY$ of positive lifts has positive dimension. Equivalently, we need the word $W=XYZ^*$ to have positive dimension.

Let $T$ be the sum of the transparent summands of $W$ with twist one. It contains the unit. Averaging monodromies on auxiliary strands and bounding the rank of the error allow us to prove the trace inequality $d(T)/d(W)>0$, where $d$ denotes spherical dimension. If $d(T)$ were nonpositive, a suitable symmetric power of $T$ would still contain the unit but have dimension zero. Applying the same trace estimate to this power gives a contradiction.

We write $c$ for the braiding, $\one$ for the unit and $XY$ for $X\otimes Y$. We suppress the canonical associativity and duality identifications.

\section{Reduction of the M\"uger center}\label{sec:red}

De-equivariantization reduces the M\"uger center to $\Vect$ or $\sVec$. Sphericalization then gives us a trace. Both operations preserve finiteness of braid images at each fixed number of strands, provided we assume finiteness for all objects at that number.

\subsection{De-equivariantization and sphericalization}

An object is \emph{transparent} if its double braiding with every object is the identity. The transparent objects form the M\"uger center~$\C'$. By Deligne's theorem~\cite[Theorem~2.43]{DGNO}, we have $\C'\simeq\Rep(H,z)$ for a finite group~$H$ and a central element~$z$ with $z^2=1$. The action of~$z$ determines the parity. The even part is the Tannakian subcategory $\E=\Rep(G)$, where $G=H/\langle z\rangle$.

Let $\D=\C_G$ be the de-equivariantization by~$\E$. Since $\E\subseteq\C'$, the free module functor $\C\to\D$ is braided and dominant. By~\cite[Propositions~4.22, 4.26 and 4.30(iii)]{DGNO},
\begin{equation}\label{eq:deeq}
  \D'\simeq(\C')_G\simeq
  \begin{cases}
    \Vect & z=1\,,\\
    \sVec & z\ne1\,,
  \end{cases}
  \qquad
  \dim(\D)=\frac{\dim(\C)}{|G|}\,,\qquad
  \FPdim(\D)=\frac{D}{|G|}\,.
\end{equation}
Indeed, $(\C')_G$ has Frobenius--Perron dimension $|H|/|G|$. When $z\ne1$, it is symmetric of dimension two and is non-Tannakian by~\cite[Corollary~4.31(ii)]{DGNO} applied to~$\C'$. This identifies it with~$\sVec$, the category of super vector spaces with the signed symmetry. Every object of~$\D$ is a summand of a free module. Naturality of the braiding identifies the action on its tensor powers with a restriction of the action on the corresponding powers of the free module. Hence finiteness passes to~$\D$.

Write $\R=\D^{\sph}$ for the sphericalization and $F\colon\R\to\D$ for the forgetful functor~\cite[Proposition~5.14]{ENO}, \cite[\S2.4.4]{DGNO}. An object of~$\R$ is a pair $(X,j_X)$ with $j_X\colon X\to X^{**}$ an isomorphism satisfying $j_X^{**}j_X=g_X$, where $g$ is the canonical monoidal isomorphism from the identity to the fourth dual. Since the double dual preserves the braiding~\cite[Exercise~8.9.2]{EGNO}, naturality gives
\begin{equation*}
  c_{X,Y}^{**}(j_X\otimes j_Y)=(j_Y\otimes j_X)c_{X,Y}\,.
\end{equation*}
Thus $c_{X,Y}$ is a morphism of lifts. It defines a braiding on~$\R$, and $F$ is braided. Faithfulness of~$F$ now gives finiteness of the braid images in~$\R$ whenever the corresponding images in~$\D$ are finite.

Let $d$ denote the canonical spherical dimension on~$\R$ and $\theta$ the corresponding ribbon twist~\cite[Proposition~8.10.12]{EGNO}. Each simple~$X$ of~$\D$ has two lifts $(X,\pm j_X)$. Indeed, take any isomorphism $u\colon X\to X^{**}$. By simplicity, $u^{**}u=\lambda g_X$ for some $\lambda\ne0$. Rescaling $u$ by either square root of $\lambda^{-1}$ gives the two lifts. On an $X$-isotypic component the lifting map has the form $j_X\otimes A$ with $A^2=1$ on the multiplicity space. Splitting into eigenspaces shows that these lifts exhaust the simples of~$\R$.

Changing the sign of $j_X$ reverses the sign of the spherical dimension. Its square is the intrinsic squared norm $|X|^2>0$ by~\cite[Theorem~2.3 and Corollary~2.10]{ENO}. Here $F$ preserves the squared norm because it preserves the duality maps and sends each simple lift to a simple object. In particular, these dimensions are real and nonzero. Since $F$ also preserves Frobenius--Perron dimensions~\cite[Proposition~4.5.7]{EGNO}, we obtain
\begin{equation}\label{eq:sph}
  \dim(\R)=2\dim(\D)\,,\qquad \FPdim(\R)=2\FPdim(\D)\,.
\end{equation}

\subsection{Transparent summands of twist one}

The functor $F$ is faithful, braided and dominant. An object of~$\R$ is therefore transparent exactly when its image in~$\D$ is transparent. By~\eqref{eq:deeq}, the transparent simples of~$\R$ are the two lifts of the unit and, in the slightly degenerate case $\D'\simeq\sVec$, the two lifts of the odd line~$\pi$. They all have Frobenius--Perron dimension one and hence are invertible.

For each such simple~$u$, we identify $c_{u,u}$ and $\theta_u$ with their scalars. The ribbon trace identity $\theta_u d(u)=\tr(c_{u,u})$ from~\cite[Remark~2.33]{DGNO} gives $\theta_u=c_{u,u}d(u)$. As $F$ preserves the braiding, the signs are as follows, with the last two rows present only when $\D'\simeq\sVec$.
\begin{equation*}
\begin{array}{c@{\qquad}c@{\qquad}r@{\qquad}r@{\qquad}r}
  u & F(u) & d(u) & c_{u,u} & \theta_u\\ \hline
  \one        & \one &  1 &  1 &  1\\
  \varepsilon & \one & -1 &  1 & -1\\
  \psi        & \pi  &  1 & -1 & -1\\
  h           & \pi  & -1 & -1 &  1
\end{array}
\end{equation*}
In particular, $h^2\simeq\one$ whenever $h$ exists, since $h^2$ lies over the unit and has dimension one. The restriction of~$F$ to the subcategory spanned by $\one,h$ is a braided equivalence with~$\sVec$. Under this equivalence $d$ is the superdimension.

For $U\in\R$, let $z_U\in\End(U)$ be the central idempotent projecting onto the sum of all transparent isotypic components. Let $e_U$ project onto those among them with twist one. Thus
\begin{equation}\label{eq:object}
  T_U:=\im e_U\simeq\one^{\oplus a}\oplus h^{\oplus b}\,,\qquad d(T_U)=a-b\,,
\end{equation}
where the $h$-summand is omitted and $b=0$ if $\D'\simeq\Vect$.

For $V\in\R$ with $d(V)\ne0$, the left coevaluation and the right evaluation define an idempotent
\begin{equation}\label{eq:cup}
  p_V=\frac{\coev_V\,\widetilde{\ev}_V}{d(V)}\in\End(VV^*)\,,\qquad
  \widetilde{\ev}_V\coev_V=d(V)\id_{\one}\,.
\end{equation}
Its image is a single copy of the unit, even when the unit occurs several times in $VV^*$. For a simple~$X$ we have the stronger identity
\begin{equation}\label{eq:simplecap}
  p_X=e_{XX^*}\,.
\end{equation}
Indeed, $\dim_{\CC}\Hom(\one,XX^*)=1$. If $h$ occurred in $XX^*$, rigidity would give a nonzero map $hX\to X$ and hence an isomorphism, since $h$ is invertible. This contradicts $d(hX)=-d(X)\ne d(X)$.

\section{Detecting transparency by monodromy}\label{sec:probe}

The idempotent $z_U$ is defined by the simple constituents of~$U$. We approximate it by a linear combination of braids. Each additional strand tests whether a summand has trivial monodromy. On a nontransparent simple, each new test reduces the normalized dimension of the common fixed subobject by at least a fixed proportion.

For a morphism~$A$ in~$\R$, put $\rk(A)=f(\im A)$. Equivalently, if $A_S$ is the induced map on multiplicity spaces $\Hom(S,-)$, then
\begin{equation*}
  \rk(A)=\sum_{S\in\Irr(\R)} f(S)\operatorname{rank}(A_S)\,.
\end{equation*}
Semisimplicity and exactness of tensor products give
\begin{equation}\label{eq:rank}
  \begin{aligned}
    \rk(A+B)&\le \rk(A)+\rk(B)\,,\\
    \rk(AB)&\le\min\{\rk(A),\rk(B)\}\,,\\
    \rk(A\otimes\id_Y)&=\rk(A)f(Y)\,.
  \end{aligned}
\end{equation}
The last identity also holds for tensoring on the left. In particular, tensoring with a nonzero object is faithful.

Choose one representative of each simple isomorphism class and set
\begin{equation*}
  L=\bigoplus_{S\in\Irr(\R)} S\,,\qquad \ell=f(L)\,,\qquad \eta=1-\ell^{-2}\,.
\end{equation*}
Since $L$ contains both lifts of the unit, $\ell\ge2$ and $0<\eta<1$. Write $M_{U,L}=c_{L,U}c_{U,L}$ for the monodromy. To test the $j$th copy of $L$ in $UL^k$, braid $U$ past the preceding copies, apply the monodromy and undo the initial move. For $1\le j\le k$ the resulting maps are
\begin{equation}\label{eq:tests}
  \begin{aligned}
    b_j&=c_{U,L^{j-1}}\otimes\id_{L^{k-j+1}}\,,\\
    g_j&=b_j^{-1}
    \bigl(\id_{L^{j-1}}\otimes M_{U,L}\otimes\id_{L^{k-j}}\bigr)b_j\,.
  \end{aligned}
\end{equation}
Each $g_j$ is natural in $U$ and, when $U$ is a tensor word, is represented by a braid on its letters and the $k$ additional strands.

\begin{lemma}[Decay on a nontransparent simple]\label{lem:decay}
Let $S$ be a nontransparent simple and let $K_k(S)\subseteq SL^k$ be the common fixed subobject of the maps~\eqref{eq:tests} for $U=S$. Then
\begin{equation*}
  f(K_k(S))\le f(S)\ell^k\eta^k\,.
\end{equation*}
\end{lemma}

\begin{proof}
Set $A=M_{S,L}-\id_{SL}$. Since $L$ contains every simple, $A\ne0$. Its image under the rigidity isomorphism $\Hom(SL,SL)\simeq\Hom(S,SLL^*)$ is
\begin{equation*}
  \widehat A=(A\otimes\id_{L^*})(\id_S\otimes\coev_L)\colon S\longrightarrow SLL^*\,.
\end{equation*}
This map is monic because its source is simple.

For any inclusion $i\colon B\hookrightarrow YS$, consider the restriction
\begin{equation*}
  a=(\id_Y\otimes A)(i\otimes\id_L)\colon BL\longrightarrow YSL\,.
\end{equation*}
Its image under the same adjunction is $(\id_Y\otimes\widehat A)i$. This is a monomorphism from $B$ that factors through $(\im a)L^*$. Taking Frobenius--Perron dimensions gives
\begin{equation}\label{eq:mate}
  \rk(a)\ge\frac{f(B)}{\ell}\,.
\end{equation}

Now apply the first $j-1$ tests to $SL^j$. Their common fixed subobject is $K_{j-1}(S)L$ by exactness. Under $b_j$ it becomes $BL$, where $B=c_{S,L^{j-1}}(K_{j-1}(S))\subseteq L^{j-1}S$. The new common fixed subobject is $\ker a$ with $Y=L^{j-1}$. Here $a$ maps $BL$ into $L^{j-1}SL$, so the last test need not preserve $BL$. By~\eqref{eq:mate},
\begin{equation*}
  f(K_j(S))=\ell f(B)-\rk(a)
  \le(\ell-\ell^{-1})f(K_{j-1}(S))\,.
\end{equation*}
Iterating from $K_0(S)=S$ proves the estimate.
\end{proof}

\begin{proposition}[Projection estimate]\label{prop:average}
Suppose the subgroup $\Gamma_k(U)\subseteq\Aut(UL^k)$ generated by the tests~\eqref{eq:tests} is finite. Its averaging idempotent
\begin{equation*}
  P_k(U)=\frac{1}{|\Gamma_k(U)|}\sum_{\gamma\in\Gamma_k(U)}\gamma
\end{equation*}
satisfies
\begin{equation}\label{eq:average}
  \rk\bigl(P_k(U)-z_U\otimes\id_{L^k}\bigr)\le f(U)\ell^k\eta^k\,.
\end{equation}
\end{proposition}

\begin{proof}
Naturality in~$U$ makes every test preserve the decomposition induced by any splitting of $U$ into simples. On a summand $SL^k$, the average projects onto the common fixed subobject. If $S$ is transparent, all tests act as the identity and the difference in~\eqref{eq:average} vanishes. Otherwise $z_U$ vanishes on this copy of $S$, and Lemma~\ref{lem:decay} bounds the rank of the average. Summing over all copies proves the claim.
\end{proof}

\section{Adjoints in a common braid representation}\label{sec:adjoints}

To compare several idempotents on the same tensor word, we need a single choice of Hermitian forms for all the braid averages. We construct the forms after adjoining the $k$ auxiliary strands. They need not be compatible with tensor products, duality or the spherical trace.

\subsection{Invariant forms and adjoint defects}

Fix a word $B$ of $s$ simple objects in~$\R$ and an integer $k\ge1$. Assume that the braid image on $s+k$ strands is finite for every object of~$\R$. Let $J$ be the direct sum of the distinct labels in $B$ and one further summand~$L$, treated as a single label. For each simple~$S$, decompose $\Hom(S,J^{s+k})$ as the direct sum of the spaces $\Hom(S,B')$ over all words $B'$ of length $s+k$ in these labels.

Start with a positive definite Hermitian form making the word summands orthogonal and average it over the finite braid image. Each braid permutes the word summands by naturality, so they remain orthogonal. The resulting forms make every colored braid an isometry between its source and target word spaces. In particular, the stabilizer of each word acts through a finite group of unitary operators. We use the same $J$ and the same forms for every reordering of $B$.

Let $\dagger$ denote the matrix adjoint in each block of $\End(BL^k)$ for these forms. It preserves $\rk$ by the multiplicity space formula. For $A\in\End(B)$ write
\begin{equation*}
  A[k]=A\otimes\id_{L^k}\,,\qquad
  \delta_B(A)=\ell^{-k}\rk\bigl(A[k]^\dagger-A[k]\bigr)\,.
\end{equation*}
Thus $\delta_B(A)$ measures the failure of $A[k]$ to be self-adjoint. For pairwise commuting $A_1,\ldots,A_t\in\End(B)$,
\begin{equation}\label{eq:product}
  \delta_B(A_1\cdots A_t)\le\sum_{i=1}^t\delta_B(A_i)\,.
\end{equation}
Indeed, in $A_t[k]^\dagger\cdots A_1[k]^\dagger$, replace the adjoints one at a time by the corresponding original maps. By~\eqref{eq:rank} the rank of each change is bounded by the rank of the factor difference. The final product equals $(A_1\cdots A_t)[k]$ by commutativity. Conjugating by a colored braid that reorders the letters of~$B$ preserves the defect because the braid acts isometrically.

\subsection{Local projections}

\begin{lemma}\label{lem:local}
For a contiguous subword $U$ of~$B$, extend $z_U$ and $e_U$ to $B$ by inserting identity maps. Then
\begin{equation}\label{eq:delta}
  \delta_B(z_U)\le 2f(B)\eta^k\,,\qquad
  \delta_B(e_U)\le 2f(B)\eta^k\,.
\end{equation}
\end{lemma}

\begin{proof}
Write $B=B_{\mathrm l}UB_{\mathrm r}$. Move the block $L^k$ to the left of $B_{\mathrm r}$ by a braiding, apply the tests on $UL^k$ and conjugate back. The resulting endomorphisms belong to the finite unitary image on $BL^k$. Tensoring on either side by a nonzero object is faithful, so $\Gamma_k(U)$ itself is finite.

Let $P$ be the transported average. It is an orthogonal projection. Transporting $z_U\otimes\id_{L^k}$ with the same outside factors gives $z_U[k]$, so~\eqref{eq:average} yields
\begin{equation*}
  \rk\bigl(P-z_U[k]\bigr)
  \le f(B_{\mathrm l})f(U)f(B_{\mathrm r})\ell^k\eta^k
  = f(B)\ell^k\eta^k\,.
\end{equation*}
Since $P^\dagger=P$, the triangle inequality for rank gives the first estimate in~\eqref{eq:delta}.

For $U=X_1\cdots X_t$ with simple letters, the balancing identity reads
\begin{equation*}
  \theta_U=\biggl(\prod_{i=1}^t\theta_{X_i}\biggr)\rho(\Delta_t^2)\,,
\end{equation*}
where $\rho(\Delta_t^2)$ denotes the action of the full twist on the block. On the enlarged word, the extension of $\theta_U$ is a scalar multiple of a unitary map and hence normal. Its spectral projection for eigenvalue one is therefore orthogonal. This projection commutes with $z_U[k]$ and their product is $e_U[k]$. The second estimate follows from~\eqref{eq:product}.
\end{proof}

For disjoint blocks we apply~\eqref{eq:product} to the exact idempotents, which commute. The group averages that bound their defects can share the same $k$ auxiliary strands, even though these averages need not commute.

\begin{lemma}[Coevaluation projection]\label{lem:p}
If $V=X_1\cdots X_t$ is a word of simples and $B=VV^*$, then
\begin{equation*}
  \delta_B(p_V)\le 2t f(V)^2\eta^k\,.
\end{equation*}
\end{lemma}

\begin{proof}
Every word of simples has nonzero spherical dimension by multiplicativity. For two such words $A,C$, consider the block braid
\begin{equation*}
  b=\id_A\otimes c_{CC^*,A^*}\colon ACC^*A^*\longrightarrow AA^*CC^*\,.
\end{equation*}
Naturality with respect to $\coev_C$ and $\widetilde{\ev}_C$ gives
\begin{equation*}
  b\coev_{AC}=\coev_A\otimes\coev_C\,,\qquad
  (\widetilde{\ev}_A\otimes\widetilde{\ev}_C)b=\widetilde{\ev}_{AC}\,.
\end{equation*}
Using~\eqref{eq:cup} and $d(AC)=d(A)d(C)$, we get $p_{AC}=b^{-1}(p_A\otimes p_C)b$. Iteration expresses $p_V$ as a braid conjugate of the product of $t$ disjoint projections $p_{X_i}=e_{X_iX_i^*}$ by~\eqref{eq:simplecap}. Apply Lemma~\ref{lem:local} and~\eqref{eq:product} on the reordered word, whose Frobenius--Perron dimension is $f(V)^2$.
\end{proof}

\section{Strict positivity and symmetric powers}\label{sec:pos}

\subsection{Compression to the coevaluation line}

Compressing an idempotent to the copy of the unit selected by $p_V$ gives its normalized spherical trace. To prove strict positivity, we use the rank estimates of Section~\ref{sec:adjoints} to find a nonzero vector in the image of $p_V[k]$ on which both enlarged idempotents agree with their adjoints.

\begin{lemma}[Strict positivity by compression]\label{lem:compression}
Let $V$ be a word of simples and equip $BL^k$, where $B=VV^*$, with the forms of Section~\ref{sec:adjoints}. For a nonzero idempotent $q\in\End(V)$, put $p=p_V$ and $E=q\otimes\id_{V^*}$. If
\begin{equation}\label{eq:threshold}
  \delta_B(p)+\delta_B(E)<1\,,
\end{equation}
then $\tr(q)/d(V)>0$.
\end{lemma}

\begin{proof}
The spherical trace formula gives
\begin{equation}\label{eq:compression}
  pEp=\lambda p\,,\qquad
  \lambda=\frac{\widetilde{\ev}_V(q\otimes\id_{V^*})\coev_V}{d(V)}
         =\frac{\tr(q)}{d(V)}\,.
\end{equation}
The rigidity isomorphism $\End(V)\simeq\Hom(\one,VV^*)$ takes $q$ to $E\coev_V$. Since $q\ne0$ and $\im p\simeq\one$ is simple, $E$ is injective on $\im p$.

Set $P=p[k]$ and $Q=E[k]$. Exactness implies that $Q$ is injective on $\im P$, and $\rk(P)=\ell^k$. By~\eqref{eq:threshold},
\begin{equation*}
  \rk(P^\dagger-P)+\rk(Q^\dagger-Q)<\rk(P)\,.
\end{equation*}
Hence in some multiplicity space there is a nonzero vector
\begin{equation*}
  v\in\im P\cap\ker(P^\dagger-P)\cap\ker(Q^\dagger-Q)\,.
\end{equation*}
Indeed, if every such intersection were zero, the map $v\mapsto((P^\dagger-P)v,(Q^\dagger-Q)v)$ would be injective on $\im P$ in every block. Summing the resulting rank inequalities with the positive weights $f(S)$ would contradict the strict bound.

Take the inner product linear in the second variable. Since $P^\dagger v=Pv=v$, $Q^\dagger v=Qv$ and $Q^2=Q$, equation~\eqref{eq:compression} gives
\begin{equation*}
  \lambda\|v\|^2
  =\langle v,PQPv\rangle
  =\langle v,Qv\rangle
  =\langle v,Q^2v\rangle
  =\|Qv\|^2>0\,.
\end{equation*}
The strict inequality follows from injectivity on $\im P$.
\end{proof}

\subsection{The sign of a fusion channel}

Let $X,Y,Z$ be simple objects of~$\R$ with $Z$ a summand of~$XY$. Apply~\eqref{eq:object} to the word $W=XYZ^*$ and write
\begin{equation*}
  T=T_W\simeq\one^{\oplus a}\oplus h^{\oplus b}\,,\qquad t=d(T)=a-b\,.
\end{equation*}
By rigidity, $a=\dim_{\CC}\Hom(Z,XY)\ge1$. We seek to prove $d(W)>0$. Applied to $e_W$, the compression lemma would give $t/d(W)>0$ once its rank hypothesis holds. This leaves open the possibility that both numbers are negative. Symmetric powers rule out that possibility.

For $r\ge1$, set $V=W^r$ and $G_r=\rho_r^W(B_r)$, with $G_1$ trivial. For finite $G_r$, put
\begin{equation}\label{eq:q}
  A_r=\frac{1}{|G_r|}\sum_{g\in G_r}g\,,\qquad q_r=e_W^{\otimes r}A_r\in\End(V)\,.
\end{equation}
By naturality, $e_W^{\otimes r}$ commutes with $G_r$, so $q_r$ is an idempotent. Its image is the invariant part of $T^{\otimes r}$. The braiding there acts by signed permutations and factors through the symmetric group. Thus $\im q_r=\Sym^r T$, the symmetric power in the symmetric category generated by~$T$. The tensor power of any chosen copy of the unit in $T$ is fixed, so $q_r\ne0$.

View $T$ as a super vector space, purely even if $h$ is absent. Its even part contributes ordinary symmetric powers and its odd part contributes exterior powers. A term of exterior degree $j$ has sign $(-1)^j$ in the superdimension. Consequently,
\begin{equation}\label{eq:super}
  \sum_{r\ge0} d(\Sym^r T)u^r
  =\frac{(1-u)^b}{(1-u)^a}=(1-u)^{-t}\qquad\text{in }\ZZ[[u]]\,.
\end{equation}
Explicitly, the coefficient of $u^r$ is $\sum_{j=0}^{\min(b,r)}(-1)^j\binom bj\binom{a+r-j-1}{r-j}$.

\begin{proposition}[Sign of a fusion channel]\label{prop:channel}
With $X,Y,Z,W,t$ as above, take
\begin{equation*}
  r=\begin{cases}
    1 & t>0\,,\\
    1-t & t\le0\,.
  \end{cases}
\end{equation*}
Suppose that, for some integer $k\ge1$, the braid image is finite for every object of~$\R$ and every $2\le n\le 6r+k$, and that
\begin{equation}\label{eq:small}
  8r f(W)^{2r}\eta^k<1\,.
\end{equation}
Then $t>0$ and $d(X)d(Y)d(Z)>0$.
\end{proposition}

\begin{proof}
Set $V=W^r$ and $B=VV^*$. The word $B$ has $6r$ simple letters and $f(B)=f(W)^{2r}$. On $BL^k$, each braid on the first $r$ copies of~$W$ acts by a block braid on the first $3r$ letters. Thus the extension of $A_r$ by identities is an orthogonal projection for the forms of Section~\ref{sec:adjoints}.

The factor $e_W^{\otimes r}$ in~\eqref{eq:q} is the product of $r$ commuting copies of $e_W$. Their product commutes with $A_r$, although an individual copy need not. Applying~\eqref{eq:product} first to the copies and then to their product and $A_r$, we obtain from Lemmas~\ref{lem:local} and~\ref{lem:p}
\begin{align*}
  \delta_B(q_r\otimes\id_{V^*})&\le 2r f(W)^{2r}\eta^k\,,\\
  \delta_B(p_V)&\le 6r f(W)^{2r}\eta^k\,.
\end{align*}
Their sum is less than one by~\eqref{eq:small}. Since $q_r$ is nonzero and the trace of an idempotent is the dimension of its image, Lemma~\ref{lem:compression} gives
\begin{equation}\label{eq:strict}
  \frac{d(\Sym^r T)}{d(W)^r}>0\,.
\end{equation}
If $t\le0$, the series in~\eqref{eq:super} is a polynomial of degree $-t$. Its coefficient of degree $r=1-t$ vanishes, contradicting~\eqref{eq:strict}. Hence $t>0$. Now $r=1$ and~\eqref{eq:strict} says $t/d(W)>0$. It follows that $d(W)=d(X)d(Y)d(Z)>0$, since $d(Z^*)=d(Z)$.
\end{proof}

\begin{remark}
For example, $\one\oplus h^{\oplus2}$ has dimension $-1$. Its symmetric square contains the unit but has dimension zero. A non-strict trace inequality would allow this cancellation.
\end{remark}

\section{Descent and weak integrality}\label{sec:end}

\subsection{Positive lifts and conjugation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~\ref{sec:red}, property~F passes from $\C$ to $\R$. For each triple of simples $X,Y,Z$ of~$\R$ with $N_{XY}^Z=\dim_{\CC}\Hom(Z,XY)>0$, we can choose $k$ large enough for~\eqref{eq:small}, since $\eta<1$. Proposition~\ref{prop:channel} gives the sign rule
\begin{equation}\label{eq:sign}
  N_{XY}^Z>0\quad\Longrightarrow\quad
  \operatorname{sgn}d(Z)=\operatorname{sgn}d(X)\operatorname{sgn}d(Y)\,.
\end{equation}

Each simple of~$\D$ has exactly one lift of positive dimension. By~\eqref{eq:sign}, every simple constituent of a product of positive lifts is again positive. The full additive subcategory $\R_+\subseteq\R$ spanned by these lifts contains the unit and is closed under direct summands, tensor products and, by sphericality, duals. The restriction $F\colon\R_+\to\D$ induces a bijection on simple isomorphism classes. On morphisms between simples it is an isomorphism, since both spaces are zero for distinct simples and the identity maps correspond for equal simples. Semisimplicity makes $F|_{\R_+}$ a tensor equivalence.

The spherical structure on $\R_+$ therefore transports to a positive spherical structure on~$\D$. Its dimension character equals the Frobenius--Perron character by uniqueness of the positive character~\cite[Proposition~3.3.6(3)]{EGNO}. Thus $\dim(\D)=\FPdim(\D)$, and~\eqref{eq:deeq} gives $\dim(\C)=\FPdim(\C)$. The existence and uniqueness of the positive spherical structure on~$\C$ follow from~\cite[Proposition~8.23]{ENO}.

For the arithmetic assertion, take $\sigma\in\Aut(\CC)$ and form ${}^{\sigma}\C$ by applying $\sigma$ to the structure constants in a skeletal presentation. The fusion rules are unchanged, and the braid matrices are obtained by applying $\sigma$ entrywise. Hence their images remain finite. The intrinsic squared norm of a simple is computed from duality maps and an isomorphism to its double dual, so it transforms by $\sigma$. Applying the preceding argument to ${}^{\sigma}\C$ gives
\begin{equation*}
  \sigma(\dim(\C))=\dim({}^{\sigma}\C)
  =\FPdim({}^{\sigma}\C)=\FPdim(\C)=\dim(\C)\,.
\end{equation*}
For a simple $X$ the positive spherical structures on the two categories likewise give
\begin{equation*}
  \sigma(f(X)^2)=\sigma(|X|^2)=|{}^{\sigma}X|^2
  =f({}^{\sigma}X)^2=f(X)^2\,.
\end{equation*}
The last equality uses only the fusion rules. Since $f(X)$ is an eigenvalue of an integral fusion matrix, $f(X)^2$ is an algebraic integer. Every embedding of $\mathbb Q(f(X)^2)$ into $\CC$ extends to an automorphism of $\CC$, so all conjugates of $f(X)^2$ coincide. Hence $f(X)^2\in\ZZ$, and summing gives $D\in\ZZ$.
\end{proof}

\subsection{A finite strand bound}

In Proposition~\ref{prop:channel} the number of strands depends on the fusion channel. We now bound it uniformly in terms of $D$ and reduce the finiteness hypothesis to a single representation.

\begin{corollary}\label{cor:bound}
Let $\C$ be a braided fusion category over $\CC$. Put $U=\bigoplus_{X\in\Irr(\C)} X$, write $D=\FPdim(\C)$ and set
\begin{equation*}
  M=\lfloor\sqrt D\rfloor\,,\qquad
  K=1+\bigl\lfloor 4D^2\log(8M D^{3M})\bigr\rfloor\,,\qquad N=6M+K\,,
\end{equation*}
where $\log$ is the natural logarithm. If $\rho_N^U(B_N)$ is finite, then $\C$ is weakly integral and admits a positive spherical structure.
\end{corollary}

\begin{proof}
For $2\le n\le N$, the action on the first $n$ strands is $\rho_n^U$ tensored with the identity of $U^{N-n}$. Since tensoring by a nonzero object is faithful, $\rho_n^U$ has finite image. For $m\ge1$ we have
\begin{equation*}
  (U^{\oplus m})^n\simeq
  \bigoplus_{(i_1,\ldots,i_n)\in\{1,\ldots,m\}^n} U^n\,.
\end{equation*}
A braid $\beta$ permutes the indices by its underlying permutation and acts between the corresponding summands by $\rho_n^U(\beta)$. Thus its action is determined by an element of the finite group $\rho_n^U(B_n)\times\mathfrak S_n$. Every object of~$\C$ is a summand of some $U^{\oplus m}$. By naturality, all braid images through $N$ strands are finite in~$\C$, hence also in $\D$ and $\R$ by Section~\ref{sec:red}.

For a simple $S\in\R$, the object $F(S)$ is simple in~$\D$, so $f(S)^2\le\FPdim(\D)\le D$. Since $f(S)\ge1$, equations~\eqref{eq:deeq} and~\eqref{eq:sph} give
\begin{equation*}
  \ell=\sum_{S\in\Irr(\R)}f(S)\le\FPdim(\R)\le2D\,,\qquad f(W)\le D^{3/2}
\end{equation*}
for every triple in Proposition~\ref{prop:channel}.

We next bound the required symmetric power. If $t>0$, then $r=1\le M$. If $t\le0$, then $b\ge a\ge1$, so $h$ exists and $r=1-a+b\le b$. Use the braiding to order the letters of $W$ as $A_1 A_2 A_3$ with $x_i=f(A_i)$ and $x_1\le x_2\le x_3$. By rigidity,
\begin{equation*}
  b=\dim_{\CC}\Hom(h,A_1 A_2 A_3)
   =\dim_{\CC}\Hom(hA_3^*,A_1 A_2)\,.
\end{equation*}
The simple $hA_3^*$ has Frobenius--Perron dimension $x_3$, so $b x_3\le x_1x_2$. It follows that $r\le b\le x_1\le\sqrt D$, hence $r\le M$ in both cases.

Finally, $\eta=1-\ell^{-2}\le\exp(-1/(4D^2))$, and the choice of $K$ gives
\begin{equation*}
  8r f(W)^{2r}\eta^K
  \le 8M D^{3M}\exp\bigl(-K/(4D^2)\bigr)<1\,.
\end{equation*}
Thus~\eqref{eq:small} holds with $k=K$ and $6r+K\le N$. Proposition~\ref{prop:channel} yields~\eqref{eq:sign} for every triple. For every conjugate category the fusion rules give the same $D$ and $N$, and the conjugate of $\rho_N^U$ still has finite image. The descent and arithmetic arguments in the proof of Theorem~\ref{thm:main} therefore apply.
\end{proof}

\begin{remark}
If $D\notin\ZZ$, then $\rho_N^U(B_N)$ is infinite. The argument leaves open whether weak integrality implies property~F and whether every fusion category admits a pivotal structure.
\end{remark}

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}